\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,booktabs,enumitem,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Two transmit antennas make half rates undecidable},
pdfauthor={Mack Grenfell},
pdfsubject={Information theory. Arguments developed by OpenAI Codex agents; checked, repaired and written by Claude Opus 5.6, under Mack Grenfell's direction. No human mathematical review or peer review.},
linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -1ex minus -.2ex}{1.3ex plus .2ex}{\normalfont\Large\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\bfseries #1.}\enspace}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dsum}{d_{\Sigma}}
\newcommand{\inn}{\sqsubset}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\setlist{topsep=3pt,itemsep=2pt,parsep=1pt}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Two transmit antennas make\\
half rates undecidable\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill v1.0.0 \enspace 2 January 2027\par}
\vspace{14pt}
\small\textbf{Abstract.}
Several transmitters share a channel, each with a message for its own
receiver. At high power, can every user have half the rate it would have
alone? With one antenna at every terminal and all gains zero or one, a
graph test answers this in polynomial time. We show that a second transmit
antenna makes the question undecidable. No algorithm answers it for all
networks, even if every coefficient is zero or one, every receiver has one
antenna, and the interference graph is acyclic with bounded degree. The same
holds for the question whether the sum of the degrees of freedom reaches half
the number of users. With two transmit and three receive antennas, or three
and two, and direct links of rank one, it is also undecidable whether every user can have one full degree of freedom.
The results hold for real and complex Gaussian channels and for noiseless
addition over any fixed finite field. They concern exact comparison and not
numerical approximation.\par
\endgroup

\section{The question and the answer}\label{intro}
There are $K$ transmitter--receiver pairs, called users. In each use of the
channel receiver $i$ observes
\begin{equation}\label{channel}
   Y_i=\sum_{j=1}^K H_{ij}X_j+Z_i .
\end{equation}
The matrices $H_{ij}$ are fixed and known to everyone. They have one column
per transmit antenna and one row per receive antenna, and $H_{ii}\ne0$.
Transmitter $j$ knows only its own message, which is independent of the
others. There is no feedback, cooperation or side information. The noise is
independent standard Gaussian, real or complex, each transmitter has average
power at most $P$ per use, and the average probability of error must tend to
zero. Write $s(P)=\frac12\log P$ in the real case and $s(P)=\log P$ in the
complex case, with binary logarithms. This is the growth of the capacity of
one interference-free link with one antenna. Rates divided by $s(P)$ at high power are called
\emph{degrees of freedom}. Users \emph{can have} given degrees of freedom if codes with vanishing
error approach them along some sequence of powers $P\to\infty$. On the networks we construct, asking for all large
powers gives the same answers.

\begin{theorem}\label{main}
Consider networks \eqref{channel} with two transmit antennas and one receive
antenna per user and every coefficient equal to $0$ or $1$. No algorithm
decides, given such a network,
\begin{enumerate}
\item whether all $K$ users can simultaneously have $1/2$ degree of freedom,
\item whether the largest sum of degrees of freedom equals $K/2$.
\end{enumerate}
\end{theorem}

\noindent The input is the list of $2K^2$ coefficients. The next statement
makes the limits precise and restricts the networks. The \emph{cross-link
graph} has an arrow $j\to i$ when $i\ne j$ and $H_{ij}\ne0$. Let $C(P)$ be the
capacity region and $C_\Sigma(P)$ the largest sum of rates in it, and put
$\dsum=\limsup_{P\to\infty}C_\Sigma(P)/s(P)$.

\begingroup\renewcommand{\thetheorem}{\ref*{main}$'$}\renewcommand{\theHtheorem}{precise}
\begin{theorem}\label{precise}
There is a computable map from words $w$ in the generators of a certain fixed
group to networks as in Theorem~\ref{main}, with the following properties.
The cross-link graph is acyclic, each user has in-degree at most $3$ and total
degree at most $9$, no directed path has more than $5$ arrows, and
$\dsum\le K/2$.
\begin{itemize}
\item If $w\ne1$ in the group, then for every $\delta>0$ and all sufficiently
large $P$, linear schemes give every user rate at least $(1/2-\delta)s(P)$. So
$C_\Sigma(P)/s(P)\to K/2$.
\item If $w=1$, then $\dsum<K/2$, and there is $\delta>0$ such that for all
sufficiently large $P$ the rate vector with all entries $(1/2-\delta)s(P)$ is outside $C(P)$. So
no codes, linear or not, reach it with vanishing error.
\end{itemize}
The word problem of the group is undecidable. The networks with $w\ne1$ do not
form a computably enumerable set.
\end{theorem}
\endgroup\addtocounter{theorem}{-1}

\noindent In particular the two questions of Theorem~\ref{main} have the same
answer on these networks.

\topic{What the second antenna changes}
Jafar introduced the internal-conflict test for half rates with one antenna at every
terminal, and proved it for transmitters that know only the topology \cite[Theorem~4.4]{Jafar}.
For known gains $0$ or $1$, \cite[Theorem~1]{half} shows that the same test decides the question and that the
decision boundary for a common target $\rho$ lies exactly there: the question is undecidable for every
rational $0<\rho<1/2$ and has a polynomial-time test for $\rho\ge1/2$.
Theorem~\ref{main} says that a second transmit antenna moves the boundary, so
that $\rho=1/2$ is on the undecidable side. Table~\ref{map} shows what is
known. Zero padding carries each undecidable entry to any larger number of antennas.

\begin{table}[ht]
\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
antennas (transmit, receive)&$0<\rho<\frac12$&$\rho=\frac12$&$\frac12<\rho<1$&$\rho=1$\\
\midrule
$(1,1)$&undecidable \cite{half}&polynomial \cite{Jafar,half}&polynomial \cite{half}&polynomial \cite{half}\\
$(2,1)$&undecidable \cite{half}&\textbf{undecidable}&not settled here&polynomial\\
$(2,3)$ and $(3,2)$&undecidable \cite{half}&\textbf{undecidable}&not settled here&\textbf{undecidable}\\
\bottomrule
\end{tabular}
\caption{Can every user have $\rho$ degrees of freedom? All coefficients are $0$
or $1$ and $\rho$ is a fixed rational. Bold entries are proved here. The last
entry of the second row is Proposition~\ref{onereceive}.}\label{map}
\end{table}

There is a simple reason for the easy case. At rate one half a one-antenna
receiver has room for exactly two signals of the common size. Two interferers
at the same receiver must therefore coincide, in the sense that either can replace the
other. Coincidence is an equivalence relation and a graph search computes it.
A user with two antennas can send two different signals, each of half the
size, and have its own receiver hear only their sum. Another receiver may hear
just one of them. Each receiver now has room for four units, and three-term
relations of linear algebra such as $x+y+z=0$ become expressible. We use them
to write down the multiplication table of a group. The methods of
\cite{half} do not reach $\rho=1/2$, since they need spare room at every
receiver, and with one antenna no method can. The recovery of the group is
also simpler here, because there is no reference signal to divide out.

\begin{theorem}\label{full}
Consider networks \eqref{channel} with every coefficient $0$ or $1$, direct
matrices $H_{ii}$ of rank one, and either two transmit and three receive
antennas per user or three transmit and two receive antennas per user. Then
$\dsum\le K$. No algorithm decides whether all users can simultaneously have
one degree of freedom along some sequence of powers, or equivalently whether $\dsum=K$. This remains true if
the cross-link graph has total degree at most three and every user either
causes no interference or receives none. The affirmative instances are not
computably enumerable, and the dichotomy of Theorem~\ref{precise} holds with
$1$ in place of $1/2$.
\end{theorem}

\begin{theorem}\label{finite}
Fix a finite field $\F$. Theorems~\ref{main}, \ref{precise} and~\ref{full} hold for the
noiseless channel $Y_i=\sum_jH_{ij}X_j$ over $\F$, with $s=\log|\F|$ in place
of $s(P)$ and the limit taken in the block length only. They hold for
vanishing average error and for the closure of the zero-error rates.
\end{theorem}

\topic{Provenance}
OpenAI Codex agents developed the arguments. Claude Opus 5.6 checked them,
repaired gaps and wrote the paper, under Mack Grenfell's direction. No person
has checked the mathematics, and the paper has not been peer reviewed.
The only outside theorem used in the proofs is the published group theorem
quoted in Section~\ref{group}.

\topic{What is not claimed}
These are statements about exact comparison, with the number of users as part
of the input. Theorem~\ref{main} does not say that $\dsum$ cannot be computed
to within a given tolerance. It says nothing about a fixed number of users. In
our networks many cross links are singular: a receiver may hear one antenna of
another user and not the other. So there is no conflict with the
criterion of \cite{modules}, where all terminals have the same number of antennas and
every cross link is zero or invertible.

\section{Related work}\label{related}
\topic{Groups from entropies}
K\"uhne and Yashfe \cite{KY} encode word problems of sofic groups in matroids
and prove that almost-multilinear representability is undecidable. Li \cite{Li}
proved undecidability of network coding and of conditional independence
implication. Yashfe \cite{Yashfe} recovers a group from a limit of entropy
functions and deduces that membership in the closed entropy cone is
undecidable. The recovery step below has the same purpose. Here it is carried
out for independent signals that are only ever observed through sums. An earlier version, for
sums with an added reference signal, is in \cite[\S\S5--6]{half}. The form
needed here is simpler and is proved in full in Section~\ref{recovery}.

\topic{Index coding}
In index coding one sender knows all the messages and broadcasts one symbol
string, and each receiver knows some of the other messages. Nunley
\cite[Theorem~1]{Nunley} shows that the comparison of the optimal broadcast
rate with a fixed rational $q$ is decidable exactly for $q\le2$. That work uses
the same group theorem. An earlier manuscript \cite[Theorem~5]{Index} treats a
rate bound given as input, and Ganz \cite{Ganz} the linear rate at
three. A broadcast rate $q$ corresponds to a common target $1/q$, so these
results match the one-antenna row of Table~\ref{map} and leave one half on the
decidable side. The models differ in two ways. Our encoders each know one
message, while an index encoder may use all of them jointly. And for one
antenna over a finite field the sum $\sum_jX_j$ is itself an index code of the same rate, since
a receiver that knows the messages it does not hear can subtract their
signals. With two antennas this fails, because different receivers hear
different combinations of the two signals of one user, and one sum of all the signals does not serve every receiver.
The index coding results therefore do not give Theorem~\ref{main}.

\topic{Feasibility of alignment}
Yetis, Gou, Jafar and Kayran \cite{Yetis}, Bresler, Cartwright and Tse
\cite{BCT}, and Gonz\'alez, Beltr\'an and Santamar\'ia \cite{GBS} study when
linear alignment is feasible on multi-antenna channels without coding across
channel uses, mostly for generic coefficients. For given coefficients that is
a finite system of polynomial equations, so it is decidable in principle.
Razaviyayn, Sanjabi and Luo \cite{RSL} show that it is NP-hard when each
receiver has at least three antennas and polynomial when no terminal has more
than two. The contrast with Theorem~\ref{main}, where terminals also have at most
two antennas, comes from allowing arbitrarily long blocks. For generic
time-varying channels with square direct links and cross links of any rank, Yuan, Sun and Jafar
\cite[Theorem~1]{YSJ} show that half of the interference-free total is always
achievable, and they study when it is optimal.

\topic{Other channels}
For real channels \cite[Theorem~1]{CI} expresses the whole region through
entropies of finitely supported variables, for every fixed matrix.
Theorem~\ref{main} implies that no algorithm decides from that formula, for all
matrices, whether the half point belongs to the region. Wydaeghe \cite{Wyd} and O'Keefe \cite{OK} construct fixed channels
with noncomputable capacity, and so do \cite{unit} for a Gaussian interference network with unit gains
and \cite{zic} for a deterministic two-user channel. Peng \cite{Peng} shows that no algorithm approximates
the capacities of several kinds of finite-alphabet multiuser channel given as input. Those results concern
numerical values of capacities, at fixed power in the Gaussian case. We found no earlier undecidability result for degrees of
freedom with several antennas.

\section{From codes to entropies}\label{codes}
The first step replaces a code by independent discrete vectors, one per user.
It has no requirement on the block length in terms of the power.

Consider codes for a fixed network with $0$--$1$ coefficients, with powers $P\to\infty$,
block lengths $T$, rates $R_i$ and error probabilities tending to zero along a
sequence. Put $D=T\,s(P)$, so $D\to\infty$. Let $x_{j,a}\in\Z^m$ consist of the floors
$\lfloor\cdot\rfloor$ of all real coordinates sent by antenna $a$ of user $j$ during the
block, so $m=T$ or $m=2T$. At receiver $i$ let $V_i$ and $I_i$ be the noiseless
contributions of user $i$ and of the other users, computed from these
integer vectors in place of the real inputs. Each is a list of one vector per receive antenna.

\begin{lemma}\label{discrete}
The families $(x_{j,a})_a$ for different users $j$ are independent. Any fixed
integer combination of the vectors $x_{j,a}$ has entropy at most $D+o(D)$, and
\begin{equation}\label{fano}
   T R_i\ \le\ H(V_i+I_i)-H(I_i)+o(D)\ \le\ H(V_i)+o(D).
\end{equation}
For a finite field let $x_{j,a}\in\F^T$ be the transmitted vectors and
$D=T\log|\F|$ with $T\to\infty$. The same statements hold.
\end{lemma}
\begin{proof}
Independence holds because encoders use independent messages, and independent
private randomness if they are randomized. For the entropy bound let $U_0$ be
an integer combination. It has mean squared norm at most $c\,T(P+1)$ with $c$
depending only on the combination. Add an independent vector $G$ uniform on the unit
cube. Then $H(U_0)=h_{\rm d}(U_0+G)$, where $h_{\rm d}$ is differential entropy, and the
Gaussian maximum entropy bound gives $\frac m2\log P+O(T)=D+O(T)$. Since
$s(P)\to\infty$ we have $O(T)=o(D)$.

Let $U$ be the true noiseless observation at a receiver, either the total or the
interference alone, as a list of $n=O(T)$ real coordinates, and let $U_0$ be
its integer version. Each coordinate of $Q=U-U_0$ is nonnegative and at most the
total number of transmit antennas. We claim
$h_{\rm d}(U+Z)=H(U_0)+O(T)$. Indeed
\[
  h_{\rm d}(U+Z)=H(U_0)-H(U_0\mid U+Z)+h_{\rm d}(U+Z\mid U_0).
\]
The last term equals $h_{\rm d}(Q+Z\mid U_0)$. It is at least $h_{\rm d}(Z)$, by conditioning on
$Q$ as well, and at most $O(T)$ by the bounded second moments. Since
$\lfloor U+Z\rfloor-U_0=\lfloor Q+Z\rfloor$, the middle term is at most
$H(\lfloor Q+Z\rfloor)=O(T)$.

Let $W_i$ be the message of user $i$, $X_i$ its transmitted block, and $J_i$
the true noiseless interference. Fano's inequality gives
$TR_i(1-o(1))-1\le I(W_i;Y_i)\le I(X_i;Y_i)=h_{\rm d}(Y_i)-h_{\rm d}(J_i+Z_i)$, because $J_i+Z_i$ is
independent of $X_i$. By the claim the right side is
$H(V_i+I_i)-H(I_i)+O(T)$. In particular $TR_i=O(D)$, so the correction
in Fano's inequality is $o(D)$. This is the first inequality in \eqref{fano}. The
second holds since $H(V_i+I_i)-H(I_i)=I(V_i;V_i+I_i)$ by independence. Over
a finite field the same argument needs no rounding and has no noise. If a
sequence of codes has bounded block lengths, repeat each code a slowly growing number of times, so that
$T\to\infty$ and the error still tends to zero.
\end{proof}

\section{Sums of independent signals}\label{sums}
We now forget the codes and work with sequences of finite-entropy random variables in
abelian groups, such as $\Z^m$ or $\F^T$ above, with a scale $L\to\infty$.
Write $h(X)=H(X)/L$ and $h(X\mid Y)=H(X\mid Y)/L$. Write $a\lesssim b$ for
$a\le b+o(1)$ and $a\simeq b$ when both $a\lesssim b$ and $b\lesssim a$. The numbers of variables and terms
stay bounded. A \emph{law} is a sequence of probability laws in the given
groups with $h$ bounded.

\begin{quote}
\emph{Convention.} When laws are added or subtracted, as in $h(U-V)$, the samples are
independent, even for two copies of one law. When variables have a joint law
that matters, we say so.
\end{quote}

\noindent For independent $U,V,W$ we use
\begin{align}
 H(U-W)+H(V)&\le H(U-V)+H(V-W),\label{triangle}\\
 H(U+V+W)+H(W)&\le H(U+W)+H(V+W),\label{submod}\\
 H(U+V)&\ge\max\{H(U),H(V)\}.\label{mono}
\end{align}
The first is the entropy form of Ruzsa's triangle inequality \cite[(16)]{Tao}:
the right side bounds $H(U-V,V-W)=H(U-W)+H(U-V\mid U-W)$, and the last term is at least
$H(U-V\mid U,W)=H(V)$. The second says that $I(U;U+W)$ does not increase when
$V$ is added. The third follows by conditioning on a summand.

Fix $c>0$. Let $U,V$ be laws with $h(U)\simeq h(V)\simeq c$. Write $U\sim V$ if
$h(U-V)\simeq c$, and call $U$ \emph{self-equivalent} if $U\sim U$.

\begin{lemma}\label{classes}
Let all laws have $h\simeq c$ except $S$, which is arbitrary.
\begin{enumerate}
\item On self-equivalent laws $\sim$ is an equivalence relation, and $U\sim-U$.
\item If $h(U-V)\lesssim c$ or $h(U+V)\lesssim c$ then $U$ and $V$ are
self-equivalent and $U\sim V$.
\item If $U\sim V$ then $h(S+U)\simeq h(S+V)$.
\item If $U,V$ are in one class, then so is their independent sum $U+V$.
\end{enumerate}
\end{lemma}
\begin{proof}
Transitivity is \eqref{triangle} with the lower bound \eqref{mono}. If $U$ is self-equivalent
take independent copies $U_1,U_2,U_3$. By \eqref{mono} and then \eqref{submod},
\[
 h(U_1+U_2)\le h(U_1+U_2-U_3)\le h(U_1-U_3)+h(U_2-U_3)-h(U_3)\simeq c ,
\]
so $U\sim-U$. This proves (1). If $h(U-V)\lesssim c$, apply \eqref{triangle}
to $U,V,U'$ with $U'$ a copy of $U$ to get $U\sim U$, and likewise for $V$. If
$h(U+V)\lesssim c$, the previous case gives $U\sim-V$ with $-V$ and hence $V$
self-equivalent, and $-V\sim V$ by (1). For (3), \eqref{triangle} gives
$h(-S-U)+h(V)\le h(-S-V)+h(V-U)$, and the same with $U,V$ exchanged. For (4)
take $W$ in the class. By \eqref{submod},
$h(U+V-W)\le h(U-W)+h(V-W)-h(W)\simeq c$, and by \eqref{mono} both
$h(U+V)$ and $h(U+V-W)$ lie between $c$ and this bound.
\end{proof}

\noindent So any signed sum of independent members of a class stays in the
class, and in the entropy of an independent sum any term may be replaced by another
member of its class or its negative.

\topic{Planes}
A \emph{plane} is a class of self-equivalent laws with $c=2$. For a law $x$
and a plane $P$ write $x\inn P$ if $h(x+P)\lesssim2$. By
Lemma~\ref{classes}(3) this does not depend on the representative of $P$.
Call planes $P,Q$ \emph{complementary} if $h(P+Q)\gtrsim4$.

\begin{lemma}\label{planes}
Let $P$ and $Q$ be planes.
\begin{enumerate}
\item If $x\inn P$ and $y\inn P$ are independent, then $x+y\inn P$ and
$h(x+y)\lesssim2$.
\item Let $x\inn P$ and $y\inn Q$ with $P,Q$ complementary, and let $x,y$ have any joint law.
Then $h(x,y\mid x+y)\simeq0$. If $x,y$ are independent,
$h(x)+h(y)\simeq h(x+y)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), \eqref{submod} gives $h(x+y+P)\le h(x+P)+h(y+P)-h(P)\lesssim2$, and \eqref{mono}
gives the last bound. For (2) take $P,Q$ independent of each other and of
the pair $(x,y)$. Conditioning further on $P,Q$ in the second expression shows
\[
 h(x,y\mid x+y)\le h(x+P,\,y+Q\mid x+y+P+Q)
  \le h(x+P)+h(y+Q)-h(x+y+P+Q).
\]
The last term is at least $h(P+Q)\gtrsim4$, by conditioning on $(x,y)$, so the right side is at most $o(1)$.
\end{proof}

\section{A group and its equations}\label{group}
A group $\Gamma$ is \emph{sofic} if for every finite $F\subseteq\Gamma$ and
$\eps>0$ there are $N$ and a map $\theta:F\to S_N$ such that, in normalized
Hamming distance, $\theta(g)\theta(h)$ is within $\eps$ of $\theta(gh)$
whenever $g,h,gh\in F$, $\theta(1)$ is within $\eps$ of the identity
permutation if $1\in F$, and $\theta(g),\theta(h)$ are at distance at least $1-\eps$ for
distinct $g,h\in F$ \cite[Definition~2.10]{KY}. We use one outside theorem.

\begin{theorem}[K\"uhne and Yashfe {\cite[Theorem~2.11]{KY}}]\label{kytheorem}
There exists a finitely presented, torsion-free sofic group with an
undecidable word problem.
\end{theorem}
\noindent Their proof combines the finitely presented, solvable,
torsion-free group with undecidable word problem of Baumslag, Gildenhuys and
Strebel \cite{BGS} with the fact that solvable groups are sofic. Fix such a
group $\Gamma$ with a finite presentation.

\topic{The equation list}
For a word $w$ we write a finite list of labels and equations $gh=k$ between
labels. There is a label $e$, and for each generator $s$ labels $s,\bar s$ with the equation
$s\bar s=e$. For each relator $x_1\cdots x_r$ take running products
$e\,x_1=p_1$, $p_1x_2=p_2$, and so on, with fresh labels $p_1,\dots,p_{r-1}$ and with $e$ as the last product.
Do the same for $w$ with every product fresh, and add a final
equation $pe=z$, where $p$ is the last product for $w$, or $e$ if $w$ is empty, and $z$ is a new label. Finally
include $eg=g$ and $ge=g$ for every label $g$. Writing this list needs no
knowledge of equality in $\Gamma$.

\begin{lemma}\label{solution}
Suppose the labels have values in some group that satisfy all equations, and the value of $z$ is not the identity. Then
$w\ne1$ in $\Gamma$.
\end{lemma}
\begin{proof}
The equation $ee=e$ makes the value of $e$ the identity. So $\bar s$ has the
inverse value of $s$, every relator has value the identity, and the values of the
generators define a homomorphism from $\Gamma$. It sends $w$ to the value of $z$.
\end{proof}

\begin{lemma}\label{permutations}
If $w\ne1$ in $\Gamma$, then for every $\eta>0$ there are arbitrarily large
$N$ and $N\times N$ permutation matrices $L_g$, one per label, with $L_e=I$ and, over every field,
\begin{equation}\label{matrices}
 \rank(L_gL_h-L_k)\le\eta N\quad(gh=k\text{ in the list}),\qquad
 \rank(I-L_z)\ge(1-\eta)N .
\end{equation}
\end{lemma}
\begin{proof}
We follow \cite[Lemma~6]{half}. Give each label its value in $\Gamma$, so $z$ has value $w$. Fix $M$ and let $F$ contain these values and
$1,w,\dots,w^M$. Take $\theta$ with tolerance $\eps/2$ and replace
$\theta(1)$ by the identity permutation. Then products in $F$ are respected
outside at most $\eps N$ points and every $\theta(g)$ with $1\ne g\in F$ fixes at most
$\eps N$ points. Let $L_g$ be the matrix of $\theta$ at the value of
$g$. A column of $L_gL_h-L_k$ vanishes at each point where the
permutations agree, so its rank is at most $\eps N$.

Let $\pi=\theta(w)$. By induction $\pi^j$ differs from $\theta(w^j)$ in at
most $(j-1)\eps N$ points for $1\le j\le M$. Since $\Gamma$ is torsion-free, $w^j\ne1$, so $\pi^j$
fixes at most $j\eps N$ points. Each point on a cycle of $\pi$ of length $j\le
M$ is fixed by $\pi^j$. So at most $\frac12M(M+1)\eps N$ points lie on cycles of
length at most $M$, and there are at most $N/(M+1)$ longer cycles. Over any
field the kernel of $I-L_z$ consists of the vectors constant on cycles, so
its dimension is the number of cycles. Hence
\[
  \dim\ker(I-L_z)\le\Big(\tfrac12M(M+1)\eps+\tfrac1{M+1}\Big)N .
\]
Choose $M$ large and then $\eps$ small. Disjoint copies of the permutations make $N$ as large as we like.
\end{proof}

\section{The network}\label{network}
Fix a word $w$ and its list. We describe a network of $K_0$ users. In
Section~\ref{sum} each user will receive four private helpers, so
$K=5K_0$.

\topic{Three kinds of user}
Call the signal on one antenna of one user a \emph{port}.
\begin{itemize}
\item A \emph{plane user} uses one antenna, with port $p$. Its own row is $(1,0)$.
\item A \emph{two-port user} sends $(x,y)$ and has own row $(1,1)$. Its
receiver hears $x+y$ and no interference.
\item A \emph{test} $[X_1,\dots,X_r]$ is a new user with one port $v$ whose
receiver hears $v+X_1+\cdots+X_r$. Here $X_1,\dots,X_r$ are ports of
\emph{different} users, $r\le3$.
\end{itemize}
Every user has its own independent message and is supposed to have one half degree of
freedom. We measure signals in units of a quarter of what a receiver can hear,
so each receiver has room for $4$ units and each user needs $2$. In the linear schemes the ports will
occupy subspaces, and Table~\ref{types} gives the intended picture. Nothing is
assumed about the actual signals beyond what the receivers enforce.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
type of port&size&intended subspace of $\F^{4N}=E_1\oplus E_2\oplus E_3\oplus E_4$\\
\midrule
axis $A_i$, $1\le i\le4$&1&$E_i$\\
plane $P_{ij}=P_{ji}$, $1\le i<j\le4$&2&$E_i\oplus E_j$\\
letter $V_{ij}(g)$, $1\le i<j\le3$&1&$u$ in $E_i$ and $-L_gu$ in $E_j$, for $u\in\F^N$\\
\bottomrule
\end{tabular}
\caption{The types of port.}\label{types}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1,>={Stealth[length=5pt]},every node/.style={font=\small}]
\begin{scope}[xshift=0cm]
 \coordinate (a1) at (0,0); \coordinate (a2) at (3.1,0);
 \coordinate (a3) at (1.55,2.7); \coordinate (a4) at (1.55,0.95);
 \draw[very thick] (a1)--(a2); \draw[very thick] (a3)--(a4);
 \draw[thick,dashed] (a1)--(a3); \draw[thick,dashed] (a2)--(a4);
 \draw[thick,dotted] (a2)--(a3); \draw[thick,dotted] (a1)--(a4);
 \foreach \p/\n/\pos in {a1/1/below left,a2/2/below right,a3/3/above,a4/4/below}
   {\fill (\p) circle (2pt); \node[\pos] at (\p) {$A_{\n}$};}
 \node[below] at (1.55,-0.02) {$P_{12}$};
 \node[left] at (0.72,1.45) {$P_{13}$};
 \node[right] at (2.38,1.45) {$P_{23}$};
 \node[font=\small] at (1.55,-1.05) {(a) axes and planes};
\end{scope}
\begin{scope}[xshift=5.2cm]
 \node[draw,circle,inner sep=1.5pt,minimum size=17pt] (uv) at (1.2,2.5) {$u,v$};
 \node[draw,rectangle,minimum size=15pt] (t1) at (0,0.9) {};
 \node[draw,rectangle,minimum size=15pt] (t2) at (2.4,0.9) {};
 \draw[->] (uv)--node[left,pos=.45]{$u$}(t1); \draw[->] (uv)--node[right,pos=.45]{$v$}(t2);
 \node (U) at (-0.75,-0.25) {$U$}; \node (r1) at (0.5,-0.25) {$A_4$};
 \node (V) at (1.75,-0.25) {$V$}; \node (r2) at (3.0,-0.25) {$A_4$};
 \draw[->] (U)--(t1); \draw[->] (r1)--(t1); \draw[->] (V)--(t2); \draw[->] (r2)--(t2);
 \node[font=\small] at (1.2,-1.05) {(b) independence of $U,V$};
\end{scope}
\begin{scope}[xshift=11.3cm,yshift=1.15cm]
 \foreach \n/\ang/\l in {r/90/r,p/162/p,q/234/q,u/306/u,v/18/v}
   \node[draw,circle,inner sep=1pt,minimum size=15pt] (\n) at (\ang:1.25) {$\l$};
 \draw[->] (r)--(p); \draw[->] (p)--(q); \draw[->] (u)--(q); \draw[->] (v)--(u); \draw[->] (r)--(v);
 \node[font=\small] at (0,-2.2) {(c) helpers of a user $r$};
\end{scope}
\end{tikzpicture}
\caption{(a) The four axes are the corners and the six planes are the edges, with $P_{34},P_{24},P_{14}$
the three inner edges. Opposite edges share a line style and are complementary planes. (b) The
two-port user $(u,v)$ hears $u+v$ at its own receiver. The squares are tests.
(c) The five users of Section~\ref{sum}. An arrow points to a receiver that hears the signal.}\label{gadgets}
\end{figure}

\topic{The construction}
For a port $x$, \emph{placing $x$ in $P_{ij}$} means adding a new plane user
of type $ij$ with port $p$ and the test $[x,p]$.
\begin{enumerate}
\item \emph{Planes.} For each of the three pairs of opposite planes,
$\{12,34\}$, $\{13,24\}$ and $\{14,23\}$, add a plane user of each type and one
arrow between them: the receiver of the second hears $p'+p$, where
$p'$ is its own port and $p$ that of the first. Once all plane users have been
added, list those of each type and add the test $[p,p']$ for each two
consecutive ones.
\item \emph{Axes.} An \emph{axis port of type $i$} is a port placed in the
three planes $P_{ia}$, $a\ne i$. For each $i<j$ there is a two-port user whose
ports are axis ports of types $i$ and $j$. A \emph{reference} to $A_i$ is an
axis port of type $i$ on a new such user that is used nowhere else.
\item \emph{Letters.} For $1\le i<j\le3$ and a label $g$, an \emph{occurrence}
of $V_{ij}(g)$ is the first port $x$ of a new two-port user $(x,y)$, where $x$
is placed in $P_{ij}$ and $y$ is an axis port of type $4$. Each use of the letter below takes a new
occurrence. List the occurrences of each letter and add the
test $[x,x',A_4]$, with a new reference, for each two consecutive ones.
\item \emph{Independence.} For two ports $U,V$ and a plane $P_{ij}$ with $i<j\le3$, add a
two-port user $(u,v)$ with both ports placed in $P_{ij}$, and the tests
$[u,U,A_4]$ and $[v,V,A_4]$ with new references. Do this for $(A_i,V_{ij}(g))$ and $(A_j,V_{ij}(g))$ for all
$i<j\le3$ and all labels $g$, with references for the axes, and for
$(V_{12}(z),V_{12}(e))$.
\item \emph{Products.} For each equation $gh=k$ add the test $[V_{12}(h),V_{23}(g),V_{13}(k)]$.
\end{enumerate}

All rows have entries $0$ and $1$. In every test the ports belong to different
users, because each use of a letter or axis has its own user. So \emph{the summands at each test
are independent}. The two ports of one user are never heard at the same
receiver apart from their own, and we make no claim about their joint law. Every
letter and every plane type has at least two occurrences. The number of users is at
most a constant times the length of the list.

\topic{Degrees}
A plane user is in at most two tests of its list and has one other use. A user with two axis ports has six placements and at most
one use as a reference. A letter occurrence $(x,y)$ has one placement for $x$ and three for $y$, at most two tests of its list and one use.
The users $(u,v)$ have four outgoing arrows. A test has at most three incoming
arrows and no outgoing one. So the total degree is at most $7$ and the in-degree
at most $3$. The only arrows that do not end at a test are the three between opposite planes,
so the graph is acyclic and a directed path has at most two arrows.

\section{What half rates force}\label{force}
Suppose all users of the network above have $1/2$ degree of freedom along some
sequence of powers. Apply Lemma~\ref{discrete} and set $L=D/4$. In the
notation of Section~\ref{sums}, every fixed integer combination of ports has $h\lesssim4$, and every user satisfies
\begin{equation}\label{halfuser}
   h(V_i+I_i)-h(I_i)\gtrsim2,\qquad h(V_i)\gtrsim2 .
\end{equation}
For a test this gives the basic upper bound
\begin{equation}\label{testbound}
   [X_1,\dots,X_r]\quad\Longrightarrow\quad h(X_1+\cdots+X_r)\lesssim2 ,
\end{equation}
with $X_1,\dots,X_r$ independent since they come from different users.

\begin{proposition}\label{table}
If all users have $1/2$ degree of freedom along a sequence of powers, there are
self-equivalent laws $A_1,A_2,A_3$ and $V_{ij}(g)$, for $1\le i<j\le3$ and all labels $g$,
with $h\simeq1$ and
\begin{align}
 h(A_1+A_2+A_3)&\simeq3,\label{t1}\\
 h(A_i+V_{ij}(g))\simeq h(A_j+V_{ij}(g))&\simeq2,\label{t2}\\
 h(A_i+A_j+V_{ij}(g))&\lesssim2,\label{t3}\\
 h(V_{12}(h)+V_{23}(g)+V_{13}(k))&\lesssim2\qquad(gh=k),\label{t4}\\
 h(V_{12}(z)+V_{12}(e))&\simeq2.\label{t5}
\end{align}
All sums are of independent samples.
\end{proposition}
\begin{proof}
\emph{Planes.} A plane port has $h(p)\gtrsim2$ by \eqref{halfuser}.
Consecutive ports of a list have $h(p+p')\lesssim2$, and they belong to
different users. By \eqref{mono} and Lemma~\ref{classes}(2) the ports of type
$ij$ are in one self-equivalent class with $c=2$, which we call $P_{ij}$. At an arrow between opposite
types the second receiver gives $h(p'+p)\gtrsim2+h(p)\simeq4$. So opposite planes are complementary. If $x$ is placed in
$P_{ij}$ then $x\inn P_{ij}$. From now on these are statements about laws, and we may take fresh independent samples of them.

\emph{Axes.} Let $x,y$ be independent samples of axis ports of types $i\ne j$, and
let $k,l$ be the other two indices. Both are in $P_{ij}$, so
$h(x+y)\lesssim2$ by Lemma~\ref{planes}(1). Also $x\inn P_{ik}$ and
$y\inn P_{jl}$, which are complementary, so Lemma~\ref{planes}(2) gives
\begin{equation}\label{axisupper}
    h(x)+h(y)\lesssim2 .
\end{equation}
If $x,y$ are instead the two ports of one user, \eqref{halfuser} gives
$h(x)+h(y)\ge h(x+y)\gtrsim2$, whatever their joint law. Take such a user, and let $x'$ be any
axis port of type $i$. By \eqref{axisupper} for $x',y$ we get $h(x')\lesssim
2-h(y)\lesssim h(x)$. So, by symmetry, all ports of type $i$ on users with two axis ports have the same size $t_i$ up to
$o(1)$. Since there is a user for each pair, $t_i+t_j\simeq2$ for all $i\ne
j$. Three indices give $t_i\simeq1$ for all $i$. The port $y$ of a letter
user is of type $4$ and $h(y)\lesssim1$ follows from \eqref{axisupper} with a port of type $1$ from another user.

If $x,x'$ are independent samples of axis ports of type $i$ with $h\simeq1$, then $x+x'\inn
P_{ia}$ for all $a\ne i$ by Lemma~\ref{planes}(1). So \eqref{axisupper} applies to
$x+x'$ and a port of type $j\ne i$, and gives $h(x+x')\lesssim1$. By Lemma~\ref{classes}(2)
these ports form one self-equivalent class $A_i$.

For $i\ne j$, Lemma~\ref{planes}(2) gives $h(A_i+A_j)\simeq2$. Since
$A_i+A_j\inn P_{ij}$, Lemma~\ref{classes}(2) with $c=2$ gives
$A_i+A_j\sim P_{ij}$. Hence $h(A_1+A_2+A_3+A_4)\simeq h(P_{12}+P_{34})\simeq4$ by
replacement, and subadditivity gives \eqref{t1}.

\emph{Letters.} Let $x,x'$ be consecutive occurrences of $V_{ij}(g)$ and let $k$ be
the third index in $\{1,2,3\}$. Then $x+x'\inn P_{ij}$ by Lemma~\ref{planes}(1), and $A_4\inn P_{k4}$, and
these planes are complementary. With \eqref{testbound} for $[x,x',A_4]$ and
Lemma~\ref{planes}(2),
\[
   h(x+x')+1\simeq h(x+x'+A_4)\lesssim2 .
\]
So $h(x+x')\lesssim1$ and $h(x),h(x')\lesssim1$. At the user $(x,y)$ we have
$h(x)+h(y)\gtrsim2$ with $h(y)\lesssim1$, so $h(x)\simeq1$. By
Lemma~\ref{classes}(2) all occurrences are in one self-equivalent class
$V_{ij}(g)$. It satisfies $V_{ij}(g)\inn P_{ij}$, and so do $A_i$ and $A_j$. This gives \eqref{t3} by Lemma~\ref{planes}(1).
Product tests give \eqref{t4}.

\emph{Independence.} Let $U,V$ be two ports with $h\simeq1$, in $P_{ij}$, joined by a
user $(u,v)$ as in step 4. As for letters, $u+U\inn P_{ij}$ and the test
$[u,U,A_4]$ gives $h(u+U)\lesssim1$. Likewise $h(v+V)\lesssim1$. The ports $u$
and $v$ may be dependent. Take samples $U,V$ independent of each other and of the pair
$(u,v)$. Then
\begin{equation}\label{key}
\begin{aligned}
 h(u+v)&\le h(u+v+U+V)\\
 &=h(U+V)+\tfrac1LI\big((u,v);u+v+U+V\big)\\
 &\le h(U+V)+\tfrac1LI\big((u,v);(u+U,v+V)\big)\\
 &\le h(U+V)+h(u+U)+h(v+V)-h(U)-h(V)\ \lesssim\ h(U+V).
\end{aligned}
\end{equation}
The left side is at least $2-o(1)$ by \eqref{halfuser}. Hence $h(U+V)\simeq2$, which gives
\eqref{t2} and \eqref{t5}.
\end{proof}

\noindent The estimate \eqref{key} is where the second antenna enters.
The receiver of $(u,v)$ hears only $u+v$, but it
certifies that two signals of \emph{other} users are independent, without
hearing them.

\section{Multiplication from sums}\label{recovery}
In this section $c=1$, and a \emph{class} is a class of self-equivalent laws of size $1$. We show that
laws as in Proposition~\ref{table} produce a group. A pair $(a,b)$ with a joint law
is treated as a law in the product group.

\begin{lemma}[Recovering summands]\label{recover}
Let $A_1,\dots,A_r$ be classes with $h(A_1+\cdots+A_r)\simeq r$. Let
$U_1,\dots,U_r$ have any joint law with $U_i\in A_i$ for each $i$. Then
$h(U_1,\dots,U_r\mid\sum_iU_i)\simeq0$. The same holds for signed sums.
\end{lemma}
\begin{proof}
Let $A=(A_1,\dots,A_r)$ be independent samples, independent of $U=(U_i)$.
Write $\Sigma$ for the sum of the entries. Conditioning further on $A$ shows
\[
 h(U\mid\Sigma U)\le h(U+A\mid\Sigma U+\Sigma A)
   \le\sum_ih(U_i+A_i)-h(\Sigma U+\Sigma A)
   \lesssim r-h(\Sigma A)\simeq0 ,
\]
using \eqref{mono} for the independent sum $\Sigma U+\Sigma A$. Classes contain the negatives of their members, which gives
signed sums.
\end{proof}

\begin{lemma}[Selecting a value]\label{select}
Let $W_1,\dots,W_r$ and a discrete $J$ have a joint law, where each $W_i$ is self-equivalent
with $h(W_i)\simeq1$ and $h(W_i\mid J)\gtrsim1$. Let $f_1,\dots,f_t$ be
nonnegative functions of the value of $J$ with $\E f_i(J)=o(1)$. Then one can
choose a value $j$ of $J$ of positive probability, at each index of the sequence, such that
$f_i(j)=o(1)$ for all $i$ and the law of each $W_i$ given $J=j$ is in the class of~$W_i$.
\end{lemma}
\begin{proof}
Let $W_i'$ be a copy of $W_i$ independent of $(W_i,J)$. Put
$u_i(j)=h(W_i-W_i'\mid J=j)$ and $v_i(j)=h(W_i\mid J=j)$. Given $J=j$ the two
terms are still independent, so $u_i(j)\ge h(W_i')$ and $u_i(j)\ge v_i(j)$.
Both differences are nonnegative functions of $j$. Their means are $o(1)$, because $\E
u_i(J)\le h(W_i-W_i')\simeq1$, $h(W_i')\simeq1$ and $\E v_i(J)\gtrsim1$. Choose
$j$ where the sum of these differences and of the $f_i$ is at most its mean. Then
$v_i(j)\simeq u_i(j)\simeq1$. By Lemma~\ref{classes}(2) the conditional law is equivalent to $W_i$.
\end{proof}

\topic{Arrows}
Let $\mathcal A$ and $\mathcal B$ be classes. An \emph{arrow} from $\mathcal A$ to $\mathcal
B$ is a class of pairs $(a,b)$, self-equivalent of size one in the product
group, with $a\in\mathcal A$ and $b\in\mathcal B$. Then $h(b\mid a)\simeq
h(a\mid b)\simeq0$. Every pair $(a',b')$ equivalent to $(a,b)$ also has its coordinates in $\mathcal A$
and $\mathcal B$. Indeed $1\gtrsim h(a-a',b-b')\ge h(a-a')+h(b'\mid a')$ and $h(a-a')\ge h(a)\simeq1$, so
$h(b'\mid a')\simeq0$, $h(a')\simeq1$ and $a'\sim a$, and likewise for $b'$. To compose an arrow $\alpha:\mathcal A\to\mathcal B$ with
$\beta:\mathcal B\to\mathcal C$, take a joint law of $(a,b,c,d)$ with $(a,b)\in\alpha$,
$(c,d)\in\beta$ and $c-b$ \emph{constant} at each index, and let
$\beta\alpha$ be the class of $(a,d)$. We call such a joint law a \emph{gluing}.

\begin{lemma}\label{groupoid}
Gluings exist. The class of $(a,d)$ is an arrow from $\mathcal A$ to $\mathcal C$ and
does not depend on the gluing. With this composition the arrows between any given
classes form a groupoid. The identity at $\mathcal A$ is the class of
$(a,a)$ with $a\in\mathcal A$, and the inverse of the class of $(a,b)$ is that of $(b,a)$.
\end{lemma}
\begin{proof}
\emph{Independence of choices.} In a gluing, $h(a,b,c,d)\le h(a)+h(b\mid
a)+h(d\mid c)\lesssim1$, so $h(a,d)\simeq1$. Take two gluings, independent of
each other, and write $\Delta a,\Delta b,\Delta c,\Delta d$ for the differences
of corresponding entries. Equivalence of the pairs gives $h(\Delta a,\Delta
b)\simeq h(\Delta c,\Delta d)\simeq1$, and $h(\Delta a)\simeq h(\Delta
b)\simeq h(\Delta c)\simeq1$. Also $\Delta c-\Delta b$ is constant. So
\[
 h(\Delta a,\Delta d)\le h(\Delta a,\Delta b)+h(\Delta d\mid\Delta c)
   \simeq1+h(\Delta c,\Delta d)-h(\Delta c)\simeq1 .
\]
Hence the two endpoint pairs are equivalent. With two copies of one gluing this
also shows self-equivalence.

\emph{Existence.} Let $r=2$ or $3$ and let $(a_i,b_i)$, $1\le i\le r$, be
independent pairs representing composable arrows. Let
$J=(a_{i+1}-b_i)_{i<r}$. Since $a_{i+1}$ and $b_i$ are in one class,
$h(J)\lesssim r-1$. Writing $Q$ for the list of all pairs, $h(Q\mid
J)=h(Q)-h(J)\gtrsim1$. Given $J$ and any single coordinate, the remaining ones
have conditional entropy $o(1)$ in total: pass from one end of a pair to the other using
$h(b_i\mid a_i)\simeq h(a_i\mid b_i)\simeq0$, and from $b_i$ to $a_{i+1}$ or back using $J$.
So every coordinate, and hence every pair, has conditional entropy
$\gtrsim1$ given $J$. By Lemma~\ref{select}, applied to all pairs and all
coordinates, there is a value $j$ such that under $J=j$ each
pair still represents its arrow. For $r=2$ this is a gluing.

\emph{Associativity.} Take $r=3$ and the law just found. Its first two pairs
form a gluing, so $(a_1,b_2)$ represents $\alpha_2\alpha_1$. Since $a_3-b_2$ is
constant, $(a_1,b_3)$ represents $\alpha_3(\alpha_2\alpha_1)$. In the same way
$(a_2,b_3)$ represents $\alpha_3\alpha_2$ and $(a_1,b_3)$ represents
$(\alpha_3\alpha_2)\alpha_1$.

\emph{Identities and inverses.} If $a,a'\in\mathcal A$ are independent,
$h(a-a',a-a')\simeq1$, so all $(a,a)$ are in one class. The joint law $(a,a,a,b)$ is a
gluing of it with the class of $(a,b)$, and $(a,b,b,a)$ is a
gluing of the latter with the class of $(b,a)$. The other sides are similar.
\end{proof}

\begin{lemma}[Recognizing a product]\label{criterion}
Let $(a,b)$, $(c,d)$ and $(p,q)$ be independent pairs representing arrows
$\alpha:\mathcal A\to\mathcal B$, $\beta:\mathcal B\to\mathcal C$ and
$\gamma:\mathcal A\to\mathcal C$. If $h(a-p,\,d-q\mid c-b)\lesssim1$, then $\beta\alpha=\gamma$.
\end{lemma}
\begin{proof}
Let $J=c-b$. It is a function of the first two pairs, so $(p,q)$ is independent of
$(J,a,d)$. For every value $j$ therefore
$f(j)=h(a-p,d-q\mid J=j)-h(p,q)\ge0$, and by hypothesis $f(J)$ has mean
$o(1)$. Carry out the existence proof of Lemma~\ref{groupoid} for the first
two pairs, including $f$ among the functions in Lemma~\ref{select}. We obtain a
gluing for which $(a,d)$ represents $\beta\alpha$ and its difference from an independent
sample of $(p,q)$ has size $h(p,q)+o(1)\simeq1$.
\end{proof}

\topic{From lines to arrows}
Assume the conclusions of Proposition~\ref{table}.

\begin{lemma}\label{lift}
Let $V=V_{ij}(g)$. There is a unique arrow $P_{ij}(g):A_i\to A_j$ represented
by pairs $(a,b)$ with $a-b\in V$. If $P_{ij}(g)=P_{ij}(g')$ then $V_{ij}(g)\sim V_{ij}(g')$.
\end{lemma}
\begin{proof}
Let $X\in A_i$, $Y\in A_j$, $S\in V$ be independent and $J=X-Y-S$. By \eqref{t3},
$h(J)\lesssim2$, so $h(X,Y,S\mid J)\gtrsim1$. Given $J$ and one of
the three, the signed sum of the other two is known, and by \eqref{t2}, or by \eqref{t1} and subadditivity, these two independent
variables have sum of size $2$, so they have
conditional entropy $o(1)$. Hence each of $X,Y,S$ has conditional entropy
$\gtrsim1$ given $J$. Apply Lemma~\ref{select} to $X,Y,S$ with the function $f(j)=h(Y,S\mid X,J=j)$.
Under $J=j$ we have $X\in A_i$, $Y\in A_j$, $X-Y=S+j\in V$, and
$h(X,Y)\le h(X)+f(j)\simeq1$.

Let $(a,b)$ and $(a',b')$ be independent pairs of size one with $a,a'\in A_i$, $b,b'\in A_j$ and
$a-b,a'-b'\in V$. Then $a-a'\in A_i$ and $b-b'\in A_j$ by
Lemma~\ref{classes}. By Lemma~\ref{recover} and $h(A_i-A_j)\simeq2$,
\[
 h(a-a',b-b')\simeq h\big((a-a')-(b-b')\big)=h\big((a-b)-(a'-b')\big)\simeq1 .
\]
So the pairs are equivalent, and with $(a',b')$ a copy of $(a,b)$ they are self-equivalent. This gives existence and
uniqueness. Finally, if pairs for $g$ and $g'$ are equivalent, the entropy of
$(a-b)-(a'-b')$ is at most that of the pair of differences, which has size one. So $a-b\sim a'-b'$.
\end{proof}

\begin{proposition}\label{group-recovery}
If laws as in Proposition~\ref{table} exist, then $w\ne1$ in $\Gamma$.
\end{proposition}
\begin{proof}
Let $gh=k$ be in the list. Take independent pairs $(a_h,b_h)$, $(a_g,b_g)$, $(a_k,b_k)$ representing
$P_{12}(h)$, $P_{23}(g)$, $P_{13}(k)$. Put
\[
  X=a_h-a_k,\qquad J=a_g-b_h,\qquad Y=b_k-b_g .
\]
These lie in $A_1,A_2,A_3$ respectively, but they are dependent. Their sum is
$(a_h-b_h)+(a_g-b_g)-(a_k-b_k)$, an independent signed sum of members of
$V_{12}(h)$, $V_{23}(g)$ and $V_{13}(k)$. By \eqref{t4} it has size at most $2+o(1)$. By
Lemma~\ref{recover} and \eqref{t1}, $h(X,J,Y)\lesssim2$. Since
$h(J)\simeq1$, we get $h(X,Y\mid J)\lesssim1$. Lemma~\ref{criterion} now gives
\begin{equation}\label{product}
   P_{23}(g)\,P_{12}(h)=P_{13}(k).
\end{equation}

Let $B_1$ be the identity at $A_1$, $B_2=P_{12}(e)$ and $B_3=P_{13}(e)$. Put
$\lambda_{ij}(g)=B_j^{-1}P_{ij}(g)B_i$, an element of the group $G$ of arrows from $A_1$ to
itself. Then $\lambda_{12}(e)=\lambda_{13}(e)=1$, and \eqref{product} reads
$\lambda_{23}(g)\lambda_{12}(h)=\lambda_{13}(k)$. The equation $ee=e$ gives
$\lambda_{23}(e)=1$. Then $ge=g$ gives $\lambda_{23}(g)=\lambda_{13}(g)$, and $eg=g$ gives
$\lambda_{12}(g)=\lambda_{13}(g)$. Call the common value $\lambda(g)$. So
$\lambda(g)\lambda(h)=\lambda(k)$ for every equation. If $\lambda(z)=1$ then
$P_{12}(z)=P_{12}(e)$, and Lemma~\ref{lift} gives $V_{12}(z)\sim
V_{12}(e)$. Then $h(V_{12}(z)+V_{12}(e))\simeq1$, against \eqref{t5}. So
$\lambda(z)\ne1$, and Lemma~\ref{solution} applies.
\end{proof}

\section{Linear schemes}\label{linear}
Here $\F$ is the field of the channel: $\mathbb R$, $\mathbb C$ or the given finite field.

\begin{lemma}\label{schemes}
Let user $j$ send a linear function of a vector $s_j$ of symbols in $\F$ over $n$ channel uses. At receiver $i$
let $D_i$ be the space of noiseless contributions of user $i$, $J_i$ the sum of the
spaces of contributions of the other users, and
$r_i=\dim(D_i+J_i)-\dim J_i$. Then for every $\delta>0$ and all
sufficiently large $P$ all users can simultaneously have rates at least
$(r_i/n-\delta)s(P)$. Over a finite field they can have rates $(r_i/n)\log|\F|$ with zero error.
\end{lemma}
\begin{proof}
Restrict $s_i$ to a space of dimension $r_i$ on which its contribution at receiver $i$ is
injective with image meeting $J_i$ only in $0$. This can only
shrink the interference elsewhere. A fixed linear map at receiver $i$ then
annihilates $J_i$ and returns $s_i$, plus noise with a fixed nonsingular
covariance in the Gaussian case. Scale all inputs by a fixed constant to meet the power
constraint, and use independent Gaussian codes over many blocks. User $i$ gets
$r_is(P)-O(1)$ bits per block of $n$ uses, where the constant does not depend on $P$.
\end{proof}

\begin{proposition}\label{achieve}
If $w\ne1$, then for every $\eta>0$ the network of Section~\ref{network} has a
linear scheme over $4N$ channel uses, for some $N$, with $r_i\ge(2-\eta)N$ for every
user.
\end{proposition}
\begin{proof}
Take $L_g$ from Lemma~\ref{permutations}. Let each port carry its own vector of symbols, mapped
isomorphically onto the subspace in Table~\ref{types}. A port $u$ or $v$ from step~4 uses the subspace of
the port $U$ or $V$ that it is tested against. The two ports of a user have independent symbols. We check the
receivers.

A plane user receives its $2N$-dimensional space, with no interference or with that of the
opposite plane, which is a complement. An axis user receives $E_i\oplus E_j$. A
letter user receives $V_{ij}(g)\oplus E_4$. For step~4, the space $V_{ij}(g)$ meets
$E_i$ and $E_j$ only in $0$, since $L_g$ is invertible. The spaces of $V_{12}(z)$ and $V_{12}(e)$ have a
sum of dimension $N+\rank(I-L_z)\ge(2-\eta)N$.

At the tests we bound the interference. For $[x,p]$ and for two planes of one type it lies in a
plane. For $[x,x',A_4]$, $[u,U,A_4]$ and $[v,V,A_4]$ it lies in
$S\oplus E_4$, where $S$ is the space of a letter or an axis. At a product test, adding
$(u,-L_hu,0)$ and $(0,L_hu,-L_gL_hu)$ in $E_1\oplus E_2\oplus E_3$ gives $(u,0,-L_gL_hu)$. So modulo the sum
of the first two spaces, the third is spanned by the vectors $(0,0,(L_gL_h-L_k)u)$,
and the interference has dimension at most $2N+\rank(L_gL_h-L_k)\le(2+\eta)N$.
In all cases the test user can send on a $2N$-dimensional space that meets the
interference in dimension at most $\eta N$.
\end{proof}

\section{\texorpdfstring{The sum, and the proof of Theorem~\ref{precise}}{The sum, and the proof of Theorem 1'}}\label{sum}
To make the sum detect unequal rates, give every user $r$ of the network four
private helpers $p,q,u,v$, each with one port named like the user. Let $d_r$
be the noiseless contribution of user $r$ at its own receiver. The
helpers' receivers hear
\begin{equation}\label{pentagon}
   p+d_r,\qquad q+p+u,\qquad u+v,\qquad v+d_r ,
\end{equation}
in the order $p,q,u,v$ (Figure~\ref{gadgets}c). The rows are $(1,0)$ or $(1,1)$. Nothing changes at the receiver of $r$. Now
$K=5K_0$, and each old user gains two outgoing arrows. Helpers have degree at
most two apart from $q$, which has in-degree two. So the total degree is at most $9$ and the in-degree at most $3$. The graph is
still acyclic, and a longest path such as
$p_1\to p_2\to t\to v\to u\to q$, from two opposite planes through a test $t$ to its helpers, has five arrows.

\begin{lemma}\label{five}
Let $d$ be a limit of normalized rate vectors along a sequence of powers. The
five coordinates of each group have sum at most $5/2$, with equality only if all are $1/2$.
\end{lemma}
\begin{proof}
The undirected graph of \eqref{pentagon} is the five-cycle $r,p,q,u,v$. Let $a\to
b$ be one of its arrows. The interference at $b$ is an independent sum containing $V_a$, so
by Lemma~\ref{discrete}
\[
 TR_b\le D-H(I_b)+o(D)\le D-H(V_a)+o(D)\le D-TR_a+o(D).
\]
So $d_a+d_b\le1$. Adding the five bounds gives the sum bound. At equality all
five are equalities, and going around the odd cycle gives $d_r=1-d_r$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{main} and~\ref{precise}]
The graph properties were checked above. Every user belongs to one group of five, so
Lemma~\ref{five} gives $\dsum\le K/2$.

\emph{The case $w\ne1$.} Take the scheme of Proposition~\ref{achieve} for a small
$\eta$. The space $D_r$ of contributions of an old user has dimension at most
$2N$ in $\F^{4N}$. Choose a $2N$-dimensional $R\supseteq D_r$, a
complement $C$, and $G=\{x+\phi(x):x\in R\}$ for an isomorphism $\phi:R\to
C$. Any two of $R,C,G$ are complementary. Let $q$ send on $R$, $p$ and $u$ on $C$, and $v$ on
$G$. In \eqref{pentagon} every helper's space is then complementary to a space containing its
interference, so it has $r_i=2N$. Old users
keep $r_i\ge(2-\eta)N$. Lemma~\ref{schemes} gives every user rate
at least $(1/2-\eta/4-\delta)s(P)$ for large $P$. As $\eta$ and $\delta$ are arbitrary,
this and $\dsum\le K/2$ prove the first bullet.

\emph{The case $w=1$.} Suppose that for every $\delta>0$ there are arbitrarily large
$P$ at which all users have rate $(1/2-\delta)s(P)$. Choose such $P_n\to\infty$
for $\delta=1/n$, and for each a code with error at most $1/n$ and rates at least
$(1/2-2/n)s(P_n)$. Restricting to the old users, whose observations are those of Section~\ref{network}, Propositions~\ref{table} and~\ref{group-recovery} give
$w\ne1$, a contradiction. If $\dsum=K/2$, there are $P_n\to\infty$ and codes
with vanishing error and normalized sum rate tending to $K/2$. Normalized rates are bounded by Lemma~\ref{discrete}, so a
subsequence of the rate vectors converges, and Lemma~\ref{five} forces the limit to be $1/2$ for all users. This is excluded by the same argument. So $\dsum<K/2$.

\emph{Undecidability.} The map from $w$ to the network is computable. An
algorithm for either question of Theorem~\ref{main} would decide whether $w=1$.
The words with $w=1$ are computably enumerable, by listing products of
conjugates of relators and their inverses. If the networks with $w\ne1$ were computably enumerable, so would be
the words with $w\ne1$, and running both enumerations would solve the word
problem.
\end{proof}

\section{Full rates with more antennas}\label{fullrates}
We prove Theorem~\ref{full}. Now each user should have one degree of freedom,
so we use $L=D$ and $c=1$. If $H_{ii}$ has rank one, its nonzero rows are equal, so $V_i$ is a function of one
sum of antenna signals and \eqref{fano} gives $TR_i\le D+o(D)$. So $\dsum\le K$, with equality only if all users have one degree of
freedom along a sequence of powers.

There are two kinds of user in both constructions. A \emph{pair user} sends $(a,b)$. Its receiver hears one
of $a$, $b$, $a+b$ and no interference. A \emph{scalar user} sends one signal
$v$, and its receiver hears $(S,\,v+B)$, where $S$ is a list of sums of signals of other users and
$B$ is one such sum. If all users have one degree of freedom, \eqref{fano} and $h(v+B\mid S)\lesssim1$ give
\begin{equation}\label{scalaruser}
   1\lesssim h(S,v+B)-h(S,B)\le h(v+B\mid S)-h(B\mid S)\lesssim1-h(B\mid S),
   \quad\text{so}\quad h(B\mid S)\simeq0 .
\end{equation}

\topic{Chains}
Each label $g$ has a list of pair users. The receivers of the first two hear
$a$ and $b$, respectively. The others are called slots, and their receivers hear $a$, unless stated otherwise. For
consecutive users $i,j$ of a list add a scalar user whose receiver hears
$(a_i+a_j,\ v+b_i+b_j)$. Pair users are independent of each other.

\begin{lemma}\label{chain}
If all users have one degree of freedom, all pairs $(a,b)$ in the list of $g$ are in one self-equivalent
class of size one, and so are the pairs $(a,-b)$. Each of $a$ and $b$ has size one at every user
of the list.
\end{lemma}
\begin{proof}
By \eqref{scalaruser}, $h(a_i+a_j,b_i+b_j)\lesssim h(a_i+a_j)\lesssim1$ for consecutive
$i,j$. Each pair has $h(a,b)\gtrsim1$, since its receiver hears a function of it. By
Lemma~\ref{classes}(2) the pairs are in one self-equivalent class. Changing the sign of $b$
does not affect these entropies.
For consecutive $i,j$, by independence,
\[
 1\gtrsim h(a_i+a_j,b_i+b_j)\ge h(a_i+a_j)+h(b_i+b_j\mid a_i,b_i,a_j)
   \ge h(a_i)+h(b_j\mid a_j).
\]
If $h(a_i)\simeq1$ then $h(b_j\mid a_j)\simeq0$, so
$h(a_j)\simeq h(a_j,b_j)\simeq1$. The first user has $h(a)\simeq1$, so this
passes along the whole list. The same argument with $a$ and $b$ exchanged
starts at the second user, and passes along the list in both directions.
\end{proof}

\topic{Two transmit and three receive antennas}
For each equation $gh=k$ take a new slot of each of $g,h,k$ and a scalar user
whose receiver hears
\begin{equation}\label{three}
 (a_h+a_k,\quad b_h+a_g,\quad v+b_g+b_k).
\end{equation}
Add one \emph{marked} user at the end of the list of $z$, whose receiver hears $a+b$.

Suppose all users have one degree of freedom. Let $x=-b$ and let $\lambda(g)$ be the
class of the pairs $(a,x)$ in the list of $g$. All three sums in \eqref{three}, without $v$, have size at most
one. By Lemma~\ref{classes}(2), $a_h\sim a_k$, $x_h\sim a_g$ and $x_g\sim x_k$.
So $\lambda(g)$ is an arrow from a class $\sigma(g)$ to a class $\tau(g)$ with
$\sigma(h)=\sigma(k)$, $\tau(h)=\sigma(g)$ and $\tau(g)=\tau(k)$ for each
equation. From $ee=e$, $ge=g$ and $eg=g$ we get $\tau(e)=\sigma(e)$,
$\sigma(g)=\tau(e)$ and $\tau(g)=\sigma(e)$. So all these classes are equal to
one class $\mathcal A$, and the $\lambda(g)$ lie in the group of arrows from $\mathcal A$ to itself. Put $J=a_g-x_h=a_g+b_h$. By \eqref{scalaruser},
\[
 h(a_h+a_k,x_g+x_k\mid J)\le h(a_h+a_k)+h(b_g+b_k\mid a_h+a_k,b_h+a_g)\lesssim1 .
\]
The three slots belong to different users, and $(-a_k,-x_k)$ also represents $\lambda(k)$. Lemma~\ref{criterion} gives
$\lambda(g)\lambda(h)=\lambda(k)$.

If $\lambda(z)$ were the identity, then at the marked user $(a,x)\sim(U,U)$ with
$U\in\mathcal A$, and $h(a+U,x+U)\simeq1$. But with $U$ independent of $(a,x)$,
\begin{equation}\label{mark}
 h(a+U,x+U)=h(a-x,a+U)\ge h(a-x)+h(a+U\mid a,x)=h(a+b)+h(U)\simeq2 ,
\end{equation}
since the marked receiver hears $a+b$. So $\lambda(z)\ne1$ and $w\ne1$ by Lemma~\ref{solution}.

Conversely let $w\ne1$ and take $L_g$ from Lemma~\ref{permutations}. Over $N$ uses a pair user with
label $g$ sends $(u,-L_gu)$ for its own $u\in\F^N$. Receivers hearing $a$ or $b$ get
$N$ dimensions, and the marked one gets $\rank(I-L_z)\ge(1-\eta)N$. In a chain,
$b_i+b_j=-L_g(a_i+a_j)$, so the interference with $v$ can be removed. In
\eqref{three}, adding $L_k$ times the first and $L_g$ times the second entry to the
last leaves $v+(L_k-L_gL_h)u_h$. So $v$ has $r_i\ge(1-\eta)N$. Lemma~\ref{schemes} gives
$(1-\eta-\delta)s(P)$ for every user.

\topic{Three transmit and two receive antennas}
Enlarge the list by two labels $m,t$, the equation $mz=t$, and $em=m$, $me=m$,
$et=t$, $te=t$. For each equation $gh=k$ take a new slot of each of $g,h,k$ and a new \emph{triple user} sending $(A,B,C)$, whose
receiver hears $A$. Add three scalar users, whose receivers hear
\begin{equation}\label{triple}
 (a_h+A,\ v+b_h+B),\qquad (a_g+B,\ v+b_g+C),\qquad (a_k+A,\ v+b_k+C).
\end{equation}
At the end of the list of $m$ add a user whose receiver hears $a$, and a
scalar user whose receiver hears $v+a+b$ from it. At the end of the list of $t$ add a
marked user whose receiver hears $a+b$.

Suppose all users have one degree of freedom. Now let $\lambda(g)$ be the class of the
pairs $(a,b)$ in the list of $g$. By \eqref{scalaruser},
the independent pairs $(a_h,b_h)$ and $(A,B)$ have a sum of size at most one,
and $h(A,B)\ge h(A)\gtrsim1$. So $(A,B)\in\lambda(h)$. The estimate in the proof of Lemma~\ref{chain} gives
$1\gtrsim h(b_h)+h(A\mid B)$, and $h(b_h)\simeq1$, so $h(B)\simeq1$. In the same way the second user in \eqref{triple} gives $(B,C)\in\lambda(g)$ and
then $h(C)\simeq1$, and the third gives $(A,C)\in\lambda(k)$. Hence $a_h\sim A\sim a_k$, $b_h\sim B\sim a_g$ and $b_g\sim C\sim b_k$. As before the
identity equations put all these in one class $\mathcal A$. The joint law $(A,B,B,C)$ is a gluing, so
$\lambda(g)\lambda(h)=\lambda(k)$.

At the additional user for $m$, \eqref{scalaruser} with empty $S$ gives $h(a+b)\simeq0$. For $U\in\mathcal
A$ independent of $(a,b)$ this gives $h(a-U,b+U)\le h(a-U)+h(a+b)\lesssim1$, so $\lambda(m)$ is the class of
$(U,-U)$. If $\lambda(t)$ were the same class, we would have $h(a-U,b+U)\simeq1$ at the marked user. But this
entropy is at least $h(a+b)+h(U)\simeq2$, as in \eqref{mark}. So $\lambda(t)\ne\lambda(m)$, and $\lambda(m)\lambda(z)=\lambda(t)$ gives
$\lambda(z)\ne1$. Hence $w\ne1$.

Conversely let $w\ne1$, and put $L_m=-I$ and $L_t=-L_z$. Pair users send $(u,L_gu)$ and triple users
$(u,L_hu,L_gL_hu)$. The equations with $m$ or $t$ hold exactly. In the chains and in the first two
observations of \eqref{triple} the interference with $v$ is $L_g$ or $L_h$ times
the first entry. In the third it is $L_k(a_k+A)+(L_gL_h-L_k)u$, where $u$ is the symbol vector of the triple user. So
$r_i\ge(1-\eta)N$. At the additional user $a+b=0$. The marked receiver hears $(I-L_z)u$.

\begin{proof}[Completion of the proof of Theorem~\ref{full}]
All coefficients are $0$ or $1$. Direct matrices have rank one. A pair user is heard by at most two
scalar users of its chain and one other. A triple user is heard by three. A scalar user hears at most three users, and
pair and triple users hear none. Unused antennas are filled with zeros. We have shown that
all users have one degree of freedom along a sequence of powers exactly when $w\ne1$,
and that in this case they do so at all large powers. The rest is as in the proof of
Theorem~\ref{precise}. If $\dsum=K$, a limit of rate vectors has all coordinates equal to one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{finite}]
Lemma~\ref{discrete} and Lemma~\ref{schemes} include the case of a finite
field. Everything in between uses only entropies of independent sums in an abelian group and
ranks over an arbitrary field. In characteristic two, $L_m=I$ and the argument is unchanged. The converse
excludes vanishing average error, and the schemes have zero error.
\end{proof}

\topic{One receive antenna}
Theorem~\ref{full} needs more than one receive antenna.
\begin{proposition}\label{onereceive}
Suppose every receiver has one antenna and all coefficients are $0$ or $1$. Transmitters may
have any numbers of antennas. All users can simultaneously have one degree of
freedom if and only if for every $j$ the row $H_{jj}$ is not in the span, over the field of the channel, of the rows $H_{ij}$, $i\ne j$.
\end{proposition}
\begin{proof}
If the condition holds there is a vector $b_j$ with $H_{ij}b_j=0$ for $i\ne j$
and $H_{jj}b_j=1$. Sending along $b_j$ removes all interference. Conversely
suppose all users have one degree of freedom and $L=D$. By \eqref{fano}, $h(I_i)\simeq0$ at
every receiver. By \eqref{mono} each row
$H_{ij}$, $i\ne j$, applied to the discrete input of user $j$ gives size $o(1)$, while $H_{jj}$ gives
size at least $1-o(1)$. If $H_{jj}$ were a combination of the others, then in the
Gaussian case it would be a rational combination, since all entries are integers, and a nonzero integer multiple of it would be a fixed
integer combination. Multiplication by a nonzero
integer is injective on $\Z^m$, so the size would be $o(1)$, a contradiction. Over a finite
field use the combination directly.
\end{proof}

\section{Small deficits}\label{deficit}
In the negative instances the sum falls short of $K/2$ or $K$. It can do so by very little.

\begin{proposition}\label{gap}
There is no computable function $\beta$ from positive integers to positive
rationals such that $K/2-\dsum\ge\beta(K)$ for every network of Theorem~\ref{precise} with $\dsum<K/2$. The corresponding statement holds for
$K-\dsum$ and the networks of Theorem~\ref{full}.
\end{proposition}
\begin{proof}
Suppose $\beta$ exists. Given $w$, build the network. List all block lengths $n$ and all linear schemes as in Lemma~\ref{schemes} with rational
matrices, or with matrices over $\F$ in the finite case, and compute the numbers $r_i$. Stop
if $\sum_ir_i/n>K/2-\beta(K)$. If $w\ne1$ the schemes of
Sections~\ref{linear} and~\ref{sum} can be chosen rational, so the search
stops. If $w=1$ then $\sum_ir_i/n\le\dsum\le K/2-\beta(K)$ by Lemma~\ref{schemes}, and it never stops. So
the words with $w\ne1$ would be computably enumerable. The second case is the same.
\end{proof}

\noindent This is a statement about separation. It does not rule out an algorithm that
approximates $\dsum$ to a given accuracy, since such an algorithm need not decide
equality. The same proofs show that the questions of Theorems~\ref{main} and~\ref{full} stay undecidable if only
linear schemes are allowed and the supremum is taken over all block lengths.

\section{Checks and open questions}\label{checks}
\topic{What was checked by computer}
The accompanying script builds the networks of Theorems~\ref{precise} and~\ref{full} from equation lists. It confirms the coefficients, antenna numbers, degrees, path lengths,
acyclicity and the rule that the ports in a test belong to different
users. For lists evaluated in finite groups, and for one list with a disturbed product, it
computes the ranks $r_i$ of the linear schemes at every user, helpers included, over $\F_2$ and $\F_3$. The loss is never more than the larger of the product defect and the number of cycles of the marked
permutation. For two words that are trivial in every group the scheme loses a whole block, as it must. It also tests
\eqref{triangle}, \eqref{submod}, the finite forms of Lemma~\ref{planes}(2) and \eqref{key}, and the
pointwise bound in Lemma~\ref{criterion} on random laws. These are finite
checks. They do not verify the limiting arguments or the reduction.

\topic{Open questions}
We do not know whether half rates are decidable with one transmit antenna and several receive antennas,
or with two transmit antennas and one receive antenna for a common target strictly between one half and one.
Is there a fixed number of users, with coefficients from a larger set as
the input, for which these questions are undecidable? Can
$\dsum$ be approximated to within a given tolerance? What happens if all terminals have the same number
of antennas and all cross links are invertible?

\end{document}